\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Interpreting the real exponential field and recovering parameters from Abel transitions},pdfauthor={Etsuo Kato}}
\definecolor{navy}{HTML}{143452}
\newcommand{\shorttitle}{Exponential fields and Abel transitions}
\title{\color{navy}Interpreting the real exponential field and\\ recovering parameters from Abel transitions}
\author{Etsuo Kato}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $A$ and $B$ be increasing $C^2$ Abel coordinates with positive derivatives for $e^x-p$ and $e^x-q$, where $p\ne q$. From order, addition and the transition $H=A\circ B^{-1}$ we interpret the real exponential field. In this field we recover the ordered pair $(p,q)$ by two limits. The first detects a translation and the second extracts the coefficient of an exponentially small error. The transition germ determines both parameters and both coordinate germs. We obtain definable approximations to $B^{-1}$ of arbitrarily high fixed exponential depth. When the limiting drift is nonconstant, we characterize definability of multiplication on the original line by definability of the numerical integers in the interpreted field, a growth inequality and a one-sided differential inequality. An equivalent primitive test applies even for constant drift. Rational changes of time give functions separated by every fixed iterate of the exponential. Whether all unequal analytic transitions define multiplication on the original line remains open.

\end{abstract}

\section{Two real lines}

Write $E_r(x)=e^x-r$. Suppose that on invariant open right rays
\[
 A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1.
\]
Throughout, $p,q\in\mathbb R$, $p\ne q$, and $A,B$ are $C^2$ with strictly positive derivatives. Iteration shows that both coordinates are unbounded. On suitable tails put
\[
 X=B^{-1},\qquad H=A\circ X,\qquad
 \mathcal M=(\mathbb R;<,+,H).
\]
Only the graph of the partial function $H$ is named. We use $t$ for time on the original line. We write $K$ for a quotient of a definable set of tuples from this line. In proofs we identify $K$ externally with the usual real field by taking numerical slopes. No definable conversion of a time into its numerical value in $K$ is presumed. A definable function on $K$ may use the full induced structure from $\mathcal M$, including quantification over times. All definability allows real parameters unless specified otherwise. Parameters in $K$ can be replaced by representatives.

The defect and its halving width are
\[
 d(t)=|H(t+1)-H(t)-1|,\qquad
 2d(t+w(t))=d(t),\quad w(t)>0.
\]
We use the parameter-free recovery of $1$ from \cite[Theorem 5.1]{G}. The estimates needed for the interpretation are proved below. The limiting drift is the continuous one-periodic function $P$ with $H(t)-t=P(t)+o(1)$ \cite[Lemma 3.1]{G}. For analytic coordinates, $P$ is nonconstant by \cite[Theorem 6.6]{T}, as applied in \cite[Section 1]{G}. The sequence observation in Section 4 and Theorems 5 and 11 assume this nonconstancy. The primitive test in Theorem 6 applies to arbitrary drift.

We use two consequences of \cite[Proposition 1.2]{G}. Nonconstant drift gives definability of $\mathbb Z$ on the time line. For arbitrary drift, if a definable set dense in an open interval admits a definable ordering of type $\omega$, then both the integers and ordinary multiplication are definable on the time line.

\medskip\noindent \textbf{Removing parameters.} For each fixed transition, either of these two objects, once definable with parameters, is definable without them. The unit $1$ is available without parameters by \cite[Theorem 5.1]{G}. Given a formula defining the integers for some parameter tuple, quantify existentially over tuples for which it defines an additive subgroup containing $1$ and disjoint from $(0,1)$. Every such subgroup contains $\mathbb Z$. If it contained a noninteger $x$, it would also contain $x-\lfloor x\rfloor\in(0,1)$, a contradiction. The floor is used only in this uniqueness argument. For multiplication, quantify over tuples for which the given formula defines an ordered field operation with the original addition, order and unit. All such operations agree on rational pairs and hence everywhere by continuity.

\medskip\noindent \textbf{Relation to earlier work.} The construction of a field from a non-affine $C^2$ function goes back to Marker, Peterzil and Pillay \cite{MPP}, as explained in \cite[Fact 1.1]{HW}. For the field construction, comparisons of derivatives in definable families and smooth local coordinates, see \cite[Theorem 3.1 and Lemmas 3.5 and 6.2, arXiv v3]{HW}. We give explicit four-tuple codes to control the inputs to the shrinking windows of \cite{G}. The Gaussian comparisons of \cite[Theorem 7]{G2} use mixed differences on the time line. Here a variable slope acts on a halving width through a representative function. This gives a global exponential on the quotient. The slow clocks of \cite[Theorem 11]{G2} take values on the time line. Our growth and differential tests take values in $K$.

Theorems 2 and 3 construct the exponential field and approximate the inverse coordinate. Proposition 4 transfers arithmetic between the lines. Theorems 5, 6 and 11 give growth and derivative tests for multiplication. Theorems 7 and 8 recover the parameters and prove rigidity. Corollaries 9 and 10 distinguish identification from the transition germ and exact definability under arithmetic. Theorem 12 compares rational changes of time.

\section{Slopes and exponential windows}

We recall the derivative estimates, (1) and the width asymptotic from \cite[Proposition 4.1 and its proof]{G}. Equation (2) is one direction of \cite[Proposition 6.2]{G}. We include the arguments to track the errors used in Section 5. In all asymptotic formulas, ordinary arithmetic is used externally.

For $F\in\{A,B\}$ with parameter $r=p,q$ respectively, write $J_F=F''/F'$. Differentiation gives
\[
 F'(E_r(x))=e^{-x}F'(x),\qquad
 J_F(E_r(x))=e^{-x}(J_F(x)-1).
\]
Choose $b$ so late that $E_r(x)>x+1$ and $e^{-x}<1/2$ for $x\ge b$. Bounds on $[b,E_r(b)]$ propagate through its successive images, giving bounded $F'$ and $J_F$. Substitution back gives $F'(x)=O(1/x)$, $J_F(x)=O(1/x)$ and $xJ_F(x)\to-1$. In particular $\log F'(x)=O(\log x)$ by integration.

Put $x=X(t)$, $\delta=q-p$ and
\[
 \mathcal D(x)=|A(e^x-q)-A(e^x-p)|=d(t).
\]
Integration of $A'$ over the fixed displacement and the bound on $J_A$ give
\[
 \mathcal D(x)=|\delta|e^{-x}A'(x)(1+O(e^{-x})). \tag{1}
\]
The logarithmic derivative $\mathcal D'/\mathcal D$ is a positive weighted average of $e^xJ_A(e^x+u)$ for $u$ between $-p$ and $-q$, hence tends to $-1$. Thus $d$ decreases strictly to zero with negative derivative on a tail. The width is unique there and its defining equation gives
\[
 X(t+w(t))-x\to\log 2,\qquad w(t)\sim (\log 2) B'(x).
\]
For the first limit integrate $\mathcal D'/\mathcal D$, first bounding the displacement by $2\log 2$. For the second use $B'(x+z)/B'(x)\to1$ uniformly for bounded $z$, by the estimate on $J_B$. More generally, for real $u$,
\[
 s(t)/w(t)\to u
 \quad\Longrightarrow\quad
 d(t+s(t))/d(t)\to 2^{-u}. \tag{2}
\]
Indeed $[B(x+z)-B(x)]/w(t)\to z/\log 2$ for each fixed signed $z$. Bracket the displacement in $X$ by taking $z=u\log 2\pm\epsilon$, then integrate $\mathcal D'/\mathcal D$.

\medskip\noindent \textbf{Lemma 1 (slope codes).} There is an interpretation of the ordered real field by four-tuples such that the numerical derivative at zero of any definable family of differentiable time-valued germs vanishing at zero is definable as a $K$-valued function of the parameters.

\medskip\noindent \emph{Proof.} Since $d$ is positive and tends to zero, $H$ cannot be affine on a tail. Choose a bounded open interval $I$ on which $H''$ has constant strict sign. Put
\[
 G_{a,b}(h)=H(a+h)-H(a)-H(b+h)+H(b),\qquad a,b\in I.
\]
Their slopes $H'(a)-H'(b)$ fill a neighborhood of zero. Positivity of such a slope is read from the order of $a,b$ and the chosen sign. A differentiable germ $f$ vanishing at zero has positive slope exactly when some positive-slope $G_{a,b}$ satisfies $G_{a,b}(h)<f(h)$ for all sufficiently small $h>0$. The forward implication uses a strictly smaller positive slope. The reverse follows by taking difference quotients. Apply this test to differences in both orders to compare slopes and detect equality.

For $u\ne z$ in $I$ take
\[
 V_{a,b,u,z}=G_{a,b}\circ G_{u,z}^{-1}
\]
near zero. The inverse exists by the inverse function theorem. For a uniform graph one can restrict its argument before inversion to $h$ with $u+h,z+h\in I$, where the derivative of $G_{u,z}$ has constant strict sign. The slopes of the $V$ cover the line since every real is a ratio of two members of a neighborhood of zero with nonzero denominator. Take equality of slopes as the equivalence relation. Sum and composition of representatives give addition and multiplication by the chain rule. All tests involve fixed families and finitely many quantified real variables. Comparison with a representative gives the last assertion. In particular $a\mapsto H'(a)$ maps $I$ definably onto an open interval in $K$, monotonically in one of the two orientations.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Theorem 2 (exponential field).} The slope field admits a definable function identified with the ordinary global exponential under the numerical slope isomorphism.

\medskip\noindent \emph{Proof.} For $u\in K$ let $V_u$ denote any representative, with the subscript indicating its class. For fixed representatives,
\[
 \frac{V_u(w(t))}{w(t)}\to u,\qquad
 \frac{V_v(d(t))}{d(t)}\to v.
\]
Define $S_u$ to consist of $v$ for which there exist representatives of $u,v$ satisfying eventually
\[
 d(t+V_u(w(t)))<V_v(d(t)).
\]
The representatives are quantified before the eventual quantifier. By (2),
\[
 (2^{-u},\infty)\subseteq S_u\subseteq[2^{-u},\infty).
\]
Thus $2^{-u}=\inf S_u$ in $K$, independently of choices. The infimum is given by the order formula for a greatest lower bound. The derivative of $u\mapsto 2^u$ at zero, now computed in $K$, is $\log 2$. Rescale the argument by its reciprocal to obtain $\exp_K$. Its inverse on positive elements gives $\log_K$.\unskip\nobreak\hfill\ensuremath{\square}

\section{A coarse coordinate and an accurate coordinate}

Fix $a\in I$ and on a small positive interval put
\[
 \Phi(h)=|H'(a+h)-H'(a)|\in K,\qquad c=|H''(a)|>0.
\]
Externally $\Phi(h)=ch(1+o(1))$ and $\Phi'(h)\to c$. The number $c$ need not be supplied as a named slope. Define on a tail
\[
 Y(t)=-\log_K\Phi(d(t)),\qquad
 U(t)=Y(t)-Y(t-1).
\]
Here and below arithmetic on these outputs takes place in $K$.

\medskip\noindent \textbf{Theorem 3 (approximation).} The function $Y$ is a definable increasing bijection between tails, externally $C^1$ with positive derivative. With $x=X(t)$,
\[
 Y(t)=x+O(\log x),\qquad Y'(t)\sim X'(t),\qquad U(t)=x+o(1).
 \tag{3}
\]
If $H''$ is Lipschitz near $a$, then $U(t)=x+O(1/x)$.

\medskip\noindent \emph{Proof.} Equation (1) and the bound on $\log A'$ give the first estimate. The derivative satisfies
\[
 \frac{Y'(t)}{X'(t)}
 =-\frac{\mathcal D(x)\Phi'(\mathcal D(x))}{\Phi(\mathcal D(x))}\frac{\mathcal D'(x)}{\mathcal D(x)}\to1.
\]
For the difference use the exact identity
\[
 d(t-1)=|A(x)-A(x+\delta)|
 =|\delta| A'(x)(1+O(1/x)).
\]
It follows that $\log(d(t-1)/d(t))=x+O(1/x)$. Replacing both defect values by their images under $\Phi$ changes this by $o(1)$. Under the Lipschitz assumption $\Phi(h)=ch(1+O(h))$, so the change is $O(1/x)$ since $d(t-1)=O(1/x)$.\unskip\nobreak\hfill\ensuremath{\square}

In particular, for large $t$,
\[
 Y(t+1)<\exp_K^{\circ 2}(Y(t)),\qquad
 Y(t+2)>\exp_K(Y(t)). \tag{4}
\]
Indeed $x/2<Y(t)<2x$ eventually and $X(t+1)=e^x-q$. These deliberately loose inequalities avoid any assumption on the sign of $Y(t)-x$.

\section{Growth and primitive tests}

Write $\mathbb Z_K$ for the set of numerical integers in $K$, defined externally using the slope isomorphism. It is important to distinguish this set from the image under $Y$ of the late time integers.

\medskip\noindent \textbf{Proposition 4 (transfer between lines).} For arbitrary drift the following conditions are equivalent.

\begin{enumerate}
\item Both $\mathbb Z$ and ordinary multiplication are definable on the time line.
\item The induced structure on $K$ defines $\mathbb Z_K$.
\item A definable subset of $K$ is dense and codense in some nonempty open interval.
\end{enumerate}

\medskip\noindent \emph{Proof.} Under (1), send a time $s$ to the slope class of $h\mapsto sh$ by Lemma 1. This numerical conversion sends the time integers to $\mathbb Z_K$.

For a direct proof of (2) $\Rightarrow$ (1), order $\mathbb Q_K\cap H'(I)$ by the first representation $m/n$ with $m,n\in\mathbb Z_K$, $n>0$, ordering pairs lexicographically by $(|m|+n,m,n)$. This is a definable ordering of type $\omega$ since each initial segment is finite. Pull the set and its ordering back through $H'$ to obtain a dense subset of $I$ with a definable ordering of type $\omega$. Apply \cite[Proposition 1.2]{G}.

The numerical rationals also give (2) $\Rightarrow$ (3). Given (3), restrict to a bounded open subinterval and use an affine map over $K$ of positive slope to place it inside $H'(I)$. The map $a\mapsto H'(a)$ of Lemma 1 is a homeomorphism there from the corresponding time interval. The preimage is dense and codense on that interval, so \cite[Theorem 7.1]{G} gives (1).\unskip\nobreak\hfill\ensuremath{\square}

Only the proof from (3) uses \cite[Theorem 7.1]{G}, which invokes the open-core theorem of Hieronymi and Walsberg \cite[Theorem A]{HW2} for expansions of the real field. The equivalence of (1) and (2) is independent of that input.

For nonconstant $P$, \cite[Proposition 1.2]{G} supplies the time integers, so (1) reduces to multiplication alone. We make no such reduction for constant $P$.

\medskip\noindent \textbf{Quotient criteria.} Hieronymi \cite[Theorem 1.8 in the preprint]{Hi} treats closed discrete ranges of positive strictly increasing sequences with successive ratio tending to one in expansions of the real field. In the observation below the range in $K$ satisfies these hypotheses after removal of a finite prefix and repetitions. Indeed each new value follows a final occurrence of the preceding value, and every bounded interval contains only finitely many values. Thus \cite{Hi} and Proposition 4 give one proof. The direct proof below parallels \cite[Theorem 2.1]{G}, where the sequences take values on the time line. Here the indices are times and the ratios lie in $K$.

\medskip\noindent \textbf{Sequence observation.} Suppose $P$ is nonconstant and a definable sequence $b_n$ in $K$, indexed by sufficiently large ordinary integers, is eventually positive, nondecreasing and unbounded, with $b_{n+1}/b_n\to1$. Then ordinary multiplication is definable on the time line.

Indeed the ratios $b_m/b_n$ are dense in $K_{>0}$. For any positive target take the first $m$ with $b_m$ at least the target times $b_n$. As $n$ tends to infinity, $m$ does too, and the relative overshoot tends to zero. Since $H'=A'(X)X'>0$, we have $H'(I)\subset K_{>0}$. Pull the ratios in $H'(I)$ back to $I$ by Lemma 1. Order the representing pairs of indices by sum and then lexicographically, retaining the first pair for each point. The resulting definable ordering has finite initial segments and infinite domain. Apply \cite[Proposition 1.2]{G}. This argument uses no copy of the ordinary integers inside $K$ as numerical slopes.

\medskip\noindent \textbf{Theorem 5 (growth test).} Suppose $P$ is nonconstant. The following are equivalent.

\begin{enumerate}
\item The original line defines ordinary multiplication.
\item There is a definable increasing $L$ on a tail of $K$ tending to infinity with $L(\exp_K y)-L(y)=O(1)$.
\item Some definable $L$ on a tail of $K$ tends to infinity and satisfies
   \[
   L(\exp_K y)\le L(y)^C
   \]
   eventually for a constant $C>1$. No monotonicity or continuity is required.
\end{enumerate}

\medskip\noindent \emph{Proof.} Under (1) convert each time $s$ to the slope class of $h\mapsto sh$ as in Proposition 4. Take $L=Y^{-1}$ followed by this conversion. By (4) the increase is eventually between zero and two. This proves (2), which implies (3).

Given (3), replace $L$ by $M(y)=\inf_{z\ge y}L(z)$ on a tail where $L>1$. This nondecreasing function tends to infinity and
\[
 M(\exp_K y)=\inf_{z\ge y}L(\exp_K z)\le M(y)^C.
\]
For sufficiently large $n$ with $M(Y(n))>\exp_K(1)$ set $b_n=\log_K\log_K M(Y(n))$. By (4), $M(Y(n+1))\le M(Y(n))^{C^2}$, so
\[
 0\le b_{n+1}-b_n\le 2\log_K C.
\]
Since $b_n\to\infty$, the sequence observation applies.\unskip\nobreak\hfill\ensuremath{\square}

For the primitive test define
\[
 v(Y(t))=\lim_{h\downarrow0}\frac{Y(t+h)-Y(t)}{\Phi(h)}. \tag{5}
\]
The variable $h$ is a time. Both numerator and denominator belong to $K$. The limit formula quantifies over positive tolerances in $K$ and positive radii in time. Externally $v(Y(t))=Y'(t)/c$, so $v$ is positive and continuous on a tail.

\medskip\noindent \textbf{Theorem 6 (primitive test).} Ordinary multiplication is definable on the time line if and only if $1/v$ has a definable primitive on a tail of $K$.

\medskip\noindent \emph{Proof.} With multiplication the numerical conversion is available. With the numerical value of $c$ as a parameter in $K$, $y\mapsto cY^{-1}(y)$ in numerical coordinates is such a primitive. Conversely if $J'=1/v$, the ordinary chain rule applied externally gives
\[
 J(Y(t))=ct+b.
\]
The constant $c$ in $K$ is recovered by taking the unit increment. Subtract the value at a fixed late time $t_0$ and divide by $c$ to convert $s\ge0$ by $[J(Y(t_0+s))-J(Y(t_0))]/c$. Extend by oddness and pull multiplication back.\unskip\nobreak\hfill\ensuremath{\square}

Theorem 6 requires no drift hypothesis. With parameters we could name the time unit directly. The result of \cite[Theorem 5.1]{G} avoids naming it. Speissegger \cite[introductory corollary]{S} obtains primitives of continuous definable functions on intervals in the Pfaffian closure of an o-minimal expansion of the real field. Here the primitive must be definable in the given induced structure. In the nonconstant case that structure already defines the infinite discrete set of late $Y(n)$.

\section{Recovering the two parameters}

The order in $H=A\circ B^{-1}$ matters. Define
\[
 T(t)=H^{-1}(H(t-1)+1),\qquad Z(t)=\log_K U(t+1).
\]
The functions are defined on tails by monotonicity of $H$ and (3).

\medskip\noindent \textbf{Theorem 7 (ordered parameter recovery).} The following formulas recover the numerical slopes $\delta=q-p$, $q$ and $p$ without supplying either parameter to the construction:
\[
 \delta=\lim_{t\to\infty}(U(T(t))-U(t)), \tag{6}
\]
\[
 q=\frac{\displaystyle\lim_{t\to\infty}
 \exp_K(Z(t))\,[Z(T(t))-Z(t)-\delta]}{1-\exp_K(-\delta)},
 \qquad p=q-\delta. \tag{7}
\]

\medskip\noindent \emph{Proof.} The two Abel equations give
\[
 X(T(t))=E_p(X(t-1))=X(t)+\delta.
\]
Thus $T(t)\to\infty$ and (3) gives (6). At the next height, (3) gives $U(t+1)=e^x-q+o(1)$. Consequently
\[
 Z(t)=x-qe^{-x}+o(e^{-x}).
\]
Applying the same expansion at $T(t)$ yields
\[
 Z(T(t))-Z(t)-\delta=q(1-e^{-\delta})e^{-x}+o(e^{-x}).
\]
Since $e^{Z(t)-x}\to1$ and $\delta\ne0$, this proves (7), including $q=0$.\unskip\nobreak\hfill\ensuremath{\square}

The limit in (6) is taken first. Subtracting a finite-time estimate of $\delta$ in (7) would require a separate error bound. For the normalization $p_b=-\log\log b$ of \cite[Section 1.1]{G2}, the base is $\exp_K(\exp_K(-p_b))$. To apply the construction to a mixed-base height map $F_{b,c}$ use $H(t)=F_{b,c}(t+2)-2$ as in \cite{G2}. The output is a pair in $K$. The formulas are independent of the anchor in numerical slope coordinates.

\medskip\noindent \textbf{Fixed-depth refinement.} Put $U_0=U$ and, for each fixed $j$,
\[
 U_{j+1}(t)=\log_K(U_j(t+1)+q).
\]
Writing $e_j(t)=U_j(t)-X(t)$ externally, we have
\[
 e_{j+1}(t)=\log(1+e_j(t+1)e^{-X(t)}).
\]
Hence for each fixed $j\ge1$,
\[
 |e_j(t)|\le 2^j |e_0(t+j)|
 \exp\left(-\sum_{i=0}^{j-1}X(t+i)\right)
\]
eventually, by induction using $|\log(1+z)|\le2|z|$ for $|z|\le1/2$. In the Lipschitz case of Theorem 3, $e_1(t)=O(e^{-2X(t)})$. Each fixed depth uses a finite formula. No variable-depth evaluation follows from this estimate.

\medskip\noindent \textbf{Theorem 8 (rigidity on a tail).} Suppose a numerical function $W$ satisfies $W(t+1)=e^{W(t)}-q$ and
\[
 c_1 U(t)\le W(t)\le c_2 U(t)
\]
on a tail for some $0<c_1<c_2$. Then $W=X$ on a tail. No regularity of $W$ is needed.

\medskip\noindent \emph{Proof.} Since $U\sim X$, both $W$ and $X$ tend to infinity. The identity
\[
 e^{W(t)-X(t)}=\frac{W(t+1)+q}{X(t+1)+q}
\]
bounds the exponential above and away from zero by comparability at the next time. Thus $W-X$ is bounded. By the mean value theorem,
\[
 |W(t+1)-X(t+1)|\ge 2|W(t)-X(t)|
\]
for all sufficiently late $t$. Iteration along each unit orbit forces equality.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Corollary 9 (identification from the transition germ).} Suppose two presentations with unequal parameters in each pair satisfy
\[
 A\circ B^{-1}=\widetilde A\circ\widetilde B^{-1}
\]
as germs at $+\infty$. Then $(p,q)=(\widetilde p,\widetilde q)$ and $A=\widetilde A$, $B=\widetilde B$ as germs.

\medskip\noindent \emph{Proof.} Choose the same slope codes and anchor on the common tail. Theorem 7 gives identical ordered parameters. Both inverse coordinates are asymptotic to the same $U$, so Theorem 8 identifies them. Invert and use $A=H\circ B$.\unskip\nobreak\hfill\ensuremath{\square}

The unequal-parameter hypothesis is essential. Taking $p=q$ and $A=B$ gives the identity transition for every such choice, so the common parameter cannot be identified from this germ.

For the mixed-base maps of \cite[Section 1.1]{G2}, the shift by two preserves equality of germs. Recovering the ordered bases fixes both affine changes of variable, so the mixed-base height germ determines both super-logarithm germs as well.

\medskip\noindent \textbf{Corollary 10 (exact recovery under arithmetic).} If the time line defines both the integers and ordinary multiplication, then $X$ is definable as a $K$-valued function on a tail. In particular, when $P$ is nonconstant, failure of this exact recovery implies failure of ordinary multiplication.

\medskip\noindent \emph{Proof.} A common tail for all depths is needed. Choose $t_*$ so late that $|e_0(t)|\le1$ and $2e^{-X(t)}\le1/2$ throughout $t\ge t_*$. If $|e_j|\le 2^{-j}$ there, the logarithm in the refinement is defined and
\[
 |e_{j+1}(t)|\le 2 e^{-X(t)} |e_j(t+1)|\le 2^{-j-1}.
\]
This proves uniform convergence on that tail.

For clarity, both the integer depth and the finite list of intermediate values can be quantified. By Proposition 4 we have the numerical conversion and $\mathbb Z_K$. We use this conversion to identify the time integer $j$ in $U(t+j)$ with its numerical image in $\mathbb Z_K$ when indexing the list. In $K$ encode a list of length $j+1$ by first sending each entry $z$ to $(1+z/(1+|z|))/2$ in $(0,1)$. Interleave their binary digits in a single number in $[0,1)$, using position $(j+1)(m-1)+i+1$ for digit $m\ge1$ of entry $0\le i\le j$. Use expansions with infinitely many zeros. The interleaved expansion also has infinitely many zeros. Digits are definable by integer parts of multiples by powers of two. Equality of all digits defines the decoding relation for each entry, with no summation required.

Require the first entry to be $U(t+j)$ and each next entry to be $\log_K(z+q)$ for the preceding entry $z$. The last entry is $U_j(t)$. The limit over integer depths is therefore definable and equals $X(t)$. The last assertion follows from \cite[Proposition 1.2]{G}.\unskip\nobreak\hfill\ensuremath{\square}

\section{One-sided control and changes of time}

\medskip\noindent \textbf{Theorem 11 (one-sided test).} Suppose $P$ is nonconstant. Ordinary multiplication is definable on the time line if and only if a definable differentiable function $J$ on a tail of $K$ tends to infinity and satisfies
\[
 J'(y)\le C/v(y)
\]
eventually for some $C>0$.

\medskip\noindent \emph{Proof.} Necessity follows from Theorem 6. For sufficiency put $a_n=J(Y(n))$. Externally $(J\circ Y)'(t)\le cC$, so $a_{n+1}-a_n\le cC$ by the mean value theorem. Fix a late integer $n_0$. The running maximum $b_n=\max_{n_0\le k\le n}a_k$ is definable by quantification over time integers. It tends to infinity with $0\le b_{n+1}-b_n\le cC$. Apply the sequence observation.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Why fixed logarithms fail.} From (3), $1/v(Y(t))\sim cB'(x)$. For each fixed $k\ge1$ write $x_0=x$, $x_{i+1}=\log(x_i+q)$. Then
\[
 B'(x)=\frac{B'(x_k)}{\prod_{i=0}^{k-1}(x_i+q)}.
\]
Each $x_i\sim\log^{\circ i}x$ for fixed $i$ and $B'(x_k)\to0$. Since $Y(t)\sim x$, the derivative of $\log_K^{\circ k}$ at $Y(t)$ exceeds $1/v(Y(t))$ by a factor tending to infinity. This excludes these individual candidates, without a claim about arbitrary expressions containing logarithms.

\medskip\noindent \textbf{Theorem 12 (rational time changes).} For each fixed positive rational $\rho$ the map
\[
 D_{\rho}(y)=Y(\rho Y^{-1}(y))
\]
is definable on a tail of $K$. For positive rationals $\rho,s$, the identity $D_{\rho}\circ D_s=D_{\rho s}$ holds as an equality of germs. If $\rho>s$ and $k\ge0$ is fixed, then eventually
\[
 D_{\rho}(y)>\exp_K^{\circ k}(D_s(y)).
\]

\medskip\noindent \emph{Proof.} Rational scaling on the time line is additive. Composition gives the identity. Write $y=Y(t)$. Eventually $\rho t>st+2k$, so monotonicity and $k$ applications of (4) give the result.\unskip\nobreak\hfill\ensuremath{\square}

In particular $D_2$ exceeds every fixed exponential iterate. There is no assertion that the maps form a definable family indexed by all rationals. Also the unit shift $S(y)=Y(Y^{-1}(y)+1)$ satisfies $S^{\circ k}(Y(t))=Y(t+k)<D_2(Y(t))$ eventually for each fixed $k$.

Miller and Tyne \cite{MT} impose cofinality of the iterates among unary functions definable in the \textbf{base} structure. A base already defining $D_2$ cannot satisfy this condition for either the exponential or $S$. If $D_2$ appears only after adding an orbit, the comparison gives no such conclusion about the base. In particular Theorem 12 does not rule out all approaches through iteration sequences.

\medskip\noindent \textbf{A single exact orbit.} Consider separately the ordinary real exponential field expanded only by $\{X(n):n\ge N\}$ for a sufficiently large integer $N$. This expansion does not define the numerical integers. As a reduct of $(\mathbb R_{\mathrm{an}},\exp)$, the base is o-minimal and exponentially bounded \cite{DM}. For $\varphi(x)=e^x-q$, eventually $\varphi(x)>x+1$ and $\varphi^{\circ 2}(x)>e^x$. Hence $\varphi^{\circ 2k}$ eventually dominates $\exp^{\circ k}$ for each $k\ge1$ by induction. The displayed set is a cofinal increasing $\varphi$-orbit. By \cite[Theorem 1 and Corollary 4]{MT} the expansion is d-minimal. Defining the integers would define the dense countable set of rationals, which cannot be a finite union of discrete sets. Thus even with exact orbit values the exponential field with just this predicate falls short of Proposition 4(2). This comparison does not identify that expansion with the induced structure on $K$.

Chernikov, Kaplan and Padgett \cite{CKP} obtain o-minimality for the real field with all restricted analytic functions and $A|_{[1,\infty)}$ when $A$ is real analytic with positive derivative and $A(e^x-c)=A(x)+1$ for $x>0$, $c\le1$. This single-coordinate result illustrates why rapid growth alone cannot settle the question here.

\section{Remaining questions}

Does every unequal analytic transition admit a definable $K$-valued solution of $W(t+1)=\exp_K(W(t))-q$ comparable to $U$ on a tail? By Theorem 8 this amounts to defining $X$ exactly. Corollary 10 proves that multiplication suffices. The converse remains open. Even an exact solution would initially return times under inversion, whereas numerical conversion requires values in $K$.

Suppose $P$ is nonconstant. For the multiplication problem, Theorem 11 asks for a divergent function whose upward derivative is sufficiently small. Theorem 5 removes differentiability altogether. If multiplication fails, every definable $K$-valued $L$ on a field tail tending to infinity must satisfy $L(\exp_K y)>L(y)^C$ for arbitrarily large $y$ for each $C>1$. Can this restriction coexist with the time changes of Theorem 12 and the exact translation in Theorem 7? The present results neither construct such an example nor exclude it.

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments, checked the proofs, searched the literature, and drafted and revised the manuscript. Google Gemini 3.1 Pro and Anthropic Claude Opus 5.6 reviewed four successive drafts. Both suggested bibliographic and domain clarifications. Claude also suggested the transfer criterion, the comparability hypothesis in Theorem 8, the two corollaries on coordinate recovery and the comparison with a single orbit. In the second review, both models suggested clarifying the drift hypothesis and numbering. Claude suggested the direct implication in Proposition 4 and the equal-parameter example after Corollary 9. In the third review, Claude suggested spelling out parameter removal for the integers and specifying both rational parameters in Theorem 12. The checks were not formalized in a proof assistant.
\end{document}